\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,hmargin=0.85in,vmargin=0.70in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174F67}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{
  pdftitle={A Lean-verified proof of Ramakrishnan's conjecture in Degree 3},
  pdfauthor={Ben Mares},
  pdfsubject={Lean verification of single-embedding injectivity and transcendence for rational Bloch groups over algebraic extensions of the rationals, including Borel volume detection.}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\overline{\Q}}
\newcommand{\B}{\mathcal B}
\newcommand{\reg}{\mathcal R}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\diag}{\operatorname{diag}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\kirbypage}[2]{\href{https://bpb-us-e2.wpmucdn.com/websites.umass.edu/dist/b/22144/files/2026/04/K3-problem-list-watermarked.pdf\#page=#1}{#2}}
\newcommand{\nstpage}[2]{\href{https://ems.press/content/serial-article-files/48226\#page=#1}{#2}}
\newcommand{\mntpage}[2]{\href{https://arxiv.org/pdf/2609.15415v1\#page=#1}{#2}}
\newcommand{\nyrpage}[2]{\href{https://arxiv.org/pdf/math/9712225v1\#page=#1}{#2}}
\newcommand{\nybpage}[2]{\href{https://arxiv.org/pdf/math/9712224v1\#page=#1}{#2}}
\newcommand{\neupage}[2]{\href{https://arxiv.org/pdf/math/9712226v2\#page=#1}{#2}}
\newcommand{\goelpage}[2]{\href{https://hexagonmath.org/pdf/2612.01631v1\#page=#1}{#2}}
\newcommand{\krispage}[2]{\href{https://hexagonmath.org/pdf/2612.01585v1\#page=#1}{#2}}
\newcommand{\zagierpage}[2]{\href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1007/978-3-540-30308-4_1/fulltext.pdf\#page=#1}{#2}}
\newcommand{\dhzpage}[2]{\href{https://arxiv.org/pdf/alg-geom/9202023v2\#page=#1}{#2}}
\newcommand{\borelpaper}[1]{\href{https://www.numdam.org/item/ASNSP_1977_4_4_4_613_0/}{#1}}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/#1}{#2}}
\newcommand{\prooflink}[2]{\href{https://github.com/maresb/degree-three-ramakrishnan/blob/main/PROOF.md\##1}{#2}}
\title[Ramakrishnan's conjecture in Degree 3]{A Lean-verified proof of\\
Ramakrishnan's conjecture in Degree 3}
\author{Ben Mares}
\address{Tensorial \\
Ferney-Voltaire, France}
\email{chern-simons@tensorial.com}

\begin{document}
\begin{abstract}
\href{https://hexagonmath.org/2612.01631v1}{Goel} announced the injectivity of the complex regulator on the rational
Bloch group of $\A$. This is the Bloch group form of Ramakrishnan's conjecture in degree~3.
This paper verifies the result in \href{https://lean-lang.org/}{Lean} for every
algebraic extension $K/\Q$ and any single embedding $K\hookrightarrow\C$.
For a nonzero class, every representative of the normalized regulator is
transcendental. The proof draws on \href{https://hexagonmath.org/2612.01585v1}{Krisman's work} on the Rogers
dilogarithm and uses \href{https://github.com/openai/math}{OpenAI's Lean library} for period comparison and
$K$-theory. \borelpaper{Borel's theorem} on volume detection
over number fields is also formalized.
\par\medskip
\centerline{\textbf{Lean repository}\quad\href{https://github.com/maresb/degree-three-ramakrishnan}{\nolinkurl{https://github.com/maresb/degree-three-ramakrishnan}}}
\end{abstract}
\maketitle
\vspace{-2\baselineskip}

\section*{Motivation}\label{sec:motivation}

The \kirbypage{1}{\emph{K3} list}~\cite[\kirbypage{177}{Problem~3.64}]{K3} asks whether every flat
$\mathrm{SU}(2)$ connection on a closed oriented $3$-manifold has a rational
Chern--Simons invariant. Nozaki, Sato and Taniguchi~\cite[\nstpage{8}{Conjecture~1.19}]{NST24}
conjectured that a Chern--Simons \nstpage{29}{critical value} of particular interest is irrational.
It belongs to the homology sphere $Y=S^3_{1/2}(5_2^*)$, obtained by surgery
on the mirror of \href{https://katlas.org/wiki/5_2}{$5_2$}, and depends only on the class of $Y$ in the integral
\nstpage{2}{homology cobordism group} $\Theta^3_{\Z}$.
For graph homology $3$-spheres such values are rational. Irrationality would therefore show that these spheres
do not generate $\Theta^3_{\Z}$~\cite[\nstpage{8}{Proposition~1.17}]{NST24}.

Mares, Nozaki and Taniguchi~\cite[\mntpage{2}{Theorem~1.2}]{MNT26} proved this last statement by combining instanton Floer theory with simplicial volume.
They also observed that Ramakrishnan's conjecture would imply the irrationality, because the representation realizing the value
has a Galois conjugate of nonzero volume~\cite[\mntpage{3}{Remark~1.7}]{MNT26}.
Deducing it from Theorem~\ref{thm:main} also requires comparing Chern--Simons values
with the regulator, which is not done here.
Irrationality would show more, namely that no nonzero multiple of $[Y]$ is
in the subgroup generated by graph homology $3$-spheres~\cite[Corollaries~\nstpage{31}{3.11} and~\nstpage{41}{5.2}]{NST24}.

\section{One embedding suffices}

\borelpaper{Borel's regulator}~\cite{Bor77} records a \zagierpage{8}{Bloch--Wigner} \zagierpage{11}{volume}~\cite{Zag07} at each complex place
of a number field. At a real embedding this volume vanishes.
Does the real period there determine the class?

\begin{theorem}[\prooflink{injectivity-and-transcendence}{Lean proof}]\label{thm:main}
Let $K/\Q$ be algebraic and $s\colon K\hookrightarrow\C$ any embedding.
The \hyperref[sec:normalization]{normalized complex regulator}
\[
             \reg_s\colon\B(K)_\Q\longrightarrow\C/\Q
\]
is $\Q$-linear and injective. If $\beta\ne0$ and $q+\Q=\reg_s(\beta)$, then $q$ is
transcendental over $\Q$.
\end{theorem}

Ramakrishnan conjectured that the Chern class map from $K_{2m-1}(\A)\otimes\Q$ to Deligne cohomology
is injective for every $m\ge1$~\cite[\href{https://doi.org/10.1090/conm/083/991982}{Conjecture~7.1.2}]{Ram89}.
Theorem~\ref{thm:main} is the Bloch group form in degree~3~\cite[\nyrpage{10}{\S4}]{neumann1995rationality},
using $K_3(K)_\Q\cong\B(K)_\Q$ by~\cite[\nyrpage{5}{\S2}]{neumann1995rationality} and passage to direct limits.
As in Ramakrishnan's conjecture, $K$ ranges over all algebraic extensions of $\Q$. Neumann and Yang state the conjecture for every
subfield of $\C$. That stronger form, which would imply Bloch
rigidity~\cite[\neupage{11}{Theorem~2.8}, \neupage{12}{Conjecture~2.9 and Theorem~2.10}]{Neu98}, is not addressed here.

In degree~3 the Chern class map takes values in $\C/T\Q$ with $T=(2\pi i)^2$. Division by $T$ identifies this with $\C/\Q$.
Up to nonzero rational factors, $T\reg_s$ is induced by the \neupage{12}{Cheeger--Simons class}~\cite{Neu98}
and has the same imaginary part as the Chern class map~\cite[\dhzpage{4}{\S1}]{DHZ00}.
Dupont, Hain and Zucker conjecture that the full classes agree~\cite[\dhzpage{4}{Conjecture~4}]{DHZ00}.

\begin{corollary}[\prooflink{rational-relations}{Lean proof}]\label{cor:rel}
For $\beta_1,\ldots,\beta_r\in\B(K)_\Q$, choose $q_j+\Q=\reg_s(\beta_j)$.
For every $c_1,\ldots,c_r\in\Q$,
\[
  \sum_j c_jq_j\in\A
  \quad\Longleftrightarrow\quad
  \sum_j c_j\beta_j=0
  \quad\Longleftrightarrow\quad
  \sum_j c_jq_j\in\Q .
\]
In particular, if the $\beta_j$ are linearly independent over $\Q$,
so are $1,q_1,\ldots,q_r$.
\end{corollary}
\begin{proof}
By linearity, $\sum_jc_jq_j$ represents $\reg_s(\sum_jc_j\beta_j)$.
Every representative of zero is rational. Theorem~\ref{thm:main}
excludes algebraic representatives for every other class.
\end{proof}

\subsection*{Scope and attribution}
The author's primary contribution is the \href{https://github.com/maresb/degree-three-ramakrishnan}{Lean formalization},
with no claim of priority for the mathematical result. Goel~\cite[\goelpage{4}{Theorem~1.2(3)}]{Goe26a}
states injectivity over $\A$. Krisman's treatment of the \zagierpage{21}{Rogers
dilogarithm}~\cite[\krispage{3}{Theorem~B} and \krispage{16}{Appendix~B}]{Kri26} inspired the
two-dimensional quotient below. The proof does not assume the motivic
hypotheses of either preprint. This paper gives an outline and refers to
Neumann and Yang~\cite{NY99} for the \nybpage{12}{regulator}, to OpenAI~\cite{OAI26}
for \oai{Curves/Cobar/Arch.lean\#L109}{path comparison}, \oai{MumfordTate/G/CoreDefs.lean\#L26-L29}{genericity}, \oai{MixedTate/Interpolation/Transfer.lean\#L290}{interpolation} and the $K$-theory \oai{MixedTate/KTheory/BorelBound.lean\#L315}{rank bound}, and
to the accompanying \href{https://github.com/maresb/degree-three-ramakrishnan/blob/main/PROOF.md}{Lean sources} for the full proof.

\subsection*{Conventions}
The formal symbols $[z]$ have $z\in K\setminus\{0,1\}$.
Write $\ell(z)=1\otimes z$ in $V=\Q\otimes_{\Z}K^\times$ and
$u\wedge v=u\otimes v-v\otimes u$ over $\Q$. A cycle is a finite
sum $b=\sum_i n_i[z_i]$, $n_i\in\Q$, with
$\partial b=\sum_i n_i\,\ell(z_i)\wedge\ell(1-z_i)=0$.
The \prooflink{definitions}{rational Bloch group} is $\ker\partial/(\ker\partial\cap F_5)$,
where $F_5$ is the span of
\[
 [x]-[y]+\left[\frac yx\right]
 -\left[\frac{1-x^{-1}}{1-y^{-1}}\right]
 +\left[\frac{1-x}{1-y}\right]
 \qquad(x,y\in K\setminus\{0,1\},\ x\ne y).
\]

\subsection*{Normalization}\label{sec:normalization}

With principal logarithms and $\tau=2\pi i$, put
\[
 \Li_2(z)=-\int_0^1\frac{\log(1-tz)}t\,dt,\qquad
 R(z)=\Li_2(z)+\tfrac12\log z\log(1-z),\qquad
 D(z)=\Im\Li_2(z)+\log|z|\arg(1-z).
\]
Here $\arg$ takes values in $(-\pi,\pi]$. For the class $\beta$ of
$b$ put $D_s(\beta)=\sum_i n_iD(s(z_i))$. In terms of the wedge of
\href{https://doi.org/10.1215/S0012-7094-99-09602-3}{Neumann and Yang}~\cite[\nybpage{12}{\S7}]{NY99},
the \prooflink{definitions}{normalization} $\reg_s(\beta)=q+\Q$ satisfies, in $\C\otimes_\Q\C$,
\begin{equation}\label{eq:normal}
  1\wedge(-2q)=\sum_i n_i\nu(s(z_i)),\qquad
  \nu(z)=\frac{\log z}{\tau}\wedge\frac{\log(1-z)}{\tau}
                  +1\wedge\frac{R(z)}{2\pi^2}.
\end{equation}
\section{Finding a nonzero volume}

The five-term identities for \zagierpage{9}{$D$} and \prooflink{five-term-identities}{$\nu$} make both sums independent
of the cycle representative. Since $\ker(v\mapsto1\wedge v)=\Q$, equation~\eqref{eq:normal} determines
$q$ modulo $\Q$. Section~\ref{sec:logs} constructs $q$. Applying
$u\otimes v\mapsto\Re u\,\Im v$ to~\eqref{eq:normal} \prooflink{volume-identity}{gives}
\begin{equation}\label{eq:volume}
                         T\Im q=D_s(\beta).
\end{equation}

\begin{lemma}[\borelpaper{Borel}~\cite{Bor77}; \prooflink{volume-detection}{Lean proof}]\label{lem:borel}
If $F$ is a number field and $\beta\in\B(F)_\Q$ has
$D_\sigma(\beta)=0$ for every $\sigma\colon F\hookrightarrow\C$, then
$\beta=0$.
\end{lemma}
\begin{proof}
For the classical result, restated using work of Bloch and Suslin, see~\cite[\nybpage{4}{Lemma~2.2} and \nybpage{17}{Theorem~9.1}]{NY99}.
Let $\mathcal K(F)$ be the third homology of OpenAI's
\oai{MixedTate/KTheory/StableTelescope.lean\#L11}{telescope}~\cite{OAI26}
of rational chains on $\mathrm{GL}_{2^k}(F)$. In the limit only
the part additive under block sums survives, a model of $K_3(F)_\Q$.
The Lean proof adapts the
\href{https://doi.org/10.1215/00127094-3121185}{Garoufalidis--Thurston--Zickert}
flag construction~\cite{GTZ15} to obtain a natural
\prooflink{homology-map}{map} $\mathcal K(F)\to\B(F)_\Q$.
A \href{https://doi.org/10.1016/0022-4049(82)90035-4}{Dupont--Sah}
argument~\cite{DS82} proves \prooflink{surjectivity}{surjectivity} already for $\mathrm{GL}_2$.

Put $F'=F(i)$ and choose one embedding at each of its $r$ complex places.
The \prooflink{rank-bound}{rank bound} gives $\dim_\Q \mathcal K(F')\le r$,
while by arithmetic interpolation the volume vectors of $\B(F')_\Q$ \prooflink{volume-span}{span}
$\C^r$ over $\C$. Thus the composite $\mathcal K(F')\to\B(F')_\Q\to\R^r$ has
$\Q$-rank $r$ and is injective. By naturality a lift of $\beta$ to $\mathcal K(F)$
maps to a class in $\mathcal K(F')$ with zero volume vector. The
\prooflink{vanishing-of-the-lift}{lift vanishes} since $\mathcal K(F)\to \mathcal K(F')$
is \prooflink{rank-bound}{injective}~\cite{OAI26}.
\end{proof}

Now let $\beta\ne0$ over $K$. The symbols of a cycle representing it
\prooflink{finite-descent}{generate a number field} $F$. The cycle condition holds already over $F$,
since the inclusion of rationalized multiplicative groups remains
injective on tensor squares. The class over $F$ is nonzero because its
image is $\beta$. Lemma~\ref{lem:borel} gives a detecting embedding of
$F$, which extends to $\sigma\colon K\hookrightarrow\C$. Thus it
\prooflink{transcendence-criterion}{suffices to prove}
\begin{equation}\label{eq:goal}
 D_\sigma(\beta)\ne0
 \quad\Longrightarrow\quad
 q\notin\A\quad\text{for every }q+\Q=\reg_s(\beta).
\end{equation}
For each symbol one of $z,1-1/z,1/(1-z)$ avoids $[1,\infty)$ at
both embeddings, since each excludes at most one choice. These cyclic
changes preserve the boundary, $D$ and $\nu$.

\section{The logarithmic correction}\label{sec:logs}

For a cycle with $m$ terms let $N=\diag(n_1,\ldots,n_m)$.
Choose a basis among the $\ell(z_i)$ and $\ell(1-z_i)$ for their span
in $V$. Let $A,B$ be their respective coordinate matrices, one row per
symbol. The cycle condition says $A^{\mathsf T}NB=B^{\mathsf T}NA$.
Consequently $W=\operatorname{im}\binom AB$ is isotropic for
\[
       \omega((x,y),(u,v))=y^{\mathsf T}Nu-x^{\mathsf T}Nv .
\]
At $s$ put $x_i=\log s(z_i)$, $y_i=\log(1-s(z_i))$,
$L=(x,y)$ and $f=\sum_i n_iR(s(z_i))$. Writing $\lambda$ for the column of logarithms
of the chosen generators at $s$ gives
\[
       L=L_0+\tau b_s,\qquad L_0=\binom AB\lambda\in W_\C,\qquad b_s\in\Q^{2m}.
\]
Indeed, clearing denominators leaves roots of unity, whose logarithms
are rational multiples of $\tau$. In~\eqref{eq:normal}, the terms
involving only $L_0$ in the sum of logarithmic wedges cancel by
isotropy. The cross terms give $1\wedge(-\omega(b_s,L)/\tau)$.
Since $T=\tau^2$, a \prooflink{logarithmic-correction}{representative} is therefore
\begin{equation}\label{eq:q}
                q=\bigl(f+\tfrac{\tau}{2}\omega(b_s,L)\bigr)/T .
\end{equation}

\section{Transport and transcendence}

For each $s(z_i)$ consider paths on $\mathbb A^1\setminus\{0,1\}$
from the unit tangent at zero to $s(z_i)$, truncated at word length two. The letters
$0,1$ denote $dt/t,dt/(t-1)$, with the latest letter on the left.
Write $V_i$ for the regularized series of iterated integrals along
the ray to $s(z_i)$ with logarithm $x_i$. The period matrix has
column $\tau^{|w|}(V_i w)_{\le2}$ for each word $w$, using concatenation.
The coefficients of $0,1,01$ in $V_i$ are $x_i,y_i,-\Li_2(s(z_i))$.
The shuffle identity gives $(V_{i,10}-V_{i,01})/2=R(s(z_i))$.

Let $P_s$ take Betti to de Rham coordinates by the direct sum of
these matrices with a unit summand. In either space, for a vector $v$
let $a$ be its unit coordinate, $k=((v_{i,0})_i,(v_{i,1})_i)$ and
$d=\tfrac12\sum_i n_i(v_{i,10}-v_{i,01})$. When all constant
coordinates $v_{i,\varnothing}$ equal $a$, matrix multiplication gives
\[
  k(P_sv)=aL+\tau k,\qquad
  d(P_sv)=af+\tfrac{\tau}{2}\omega(L,k)+Td .
\]
On the de Rham side let $U$ impose the common constant condition and
$k\in W_\C$, and put $E=U\cap\ker d$. Both spaces are rational,
homogeneous in word length and independent of the embedding.
On the Betti side, $P_s^{-1}U$ requires $k+ab_s\in W_\C$ in addition
to the common constant. Expanding $\omega(L-\tau b_s,k+ab_s)=0$ \prooflink{key-identity}{yields}
\begin{equation}\label{eq:key}
  d(P_sv)=T\bigl(d+\tfrac12\omega(b_s,k)+a q\bigr)
                  \qquad(v\in P_s^{-1}U).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Recall that $D_\sigma(\beta)\ne0$ and that $s(z_i),\sigma(z_i)\notin[1,\infty)$
for every $i$. In particular some ${n_i\ne0}$.
Suppose $q\in\Q$. Then \eqref{eq:key} gives rational equations for
$P_s^{-1}E$. Extend $s(z_i)\mapsto\sigma(z_i)$ to an automorphism
$\alpha$ of $\C$. By \prooflink{path-conjugacy}{path conjugacy},
the system for $P_\sigma$ is conjugate to that for $P_s$.
Homogeneity of $E$ makes $P_s^{-1}E$ stable under the conjugated grading
operators, so this rational Betti space defines a subobject. By
\prooflink{transport}{transport}~\cite{OAI26},
the conjugate system has a \prooflink{rational-betti-subspace}{rational Betti subspace} with de Rham image
$\alpha E=E$. This subspace must be $P_\sigma^{-1}E$, which is therefore
stable under complex conjugation. With $q_\sigma$ given by~\eqref{eq:q} at $\sigma$,
it contains a vector with $a=1$, $k=-b_\sigma$ and $d=-q_\sigma$, by~\eqref{eq:key}. Averaging it with its conjugate gives a
\prooflink{rational-values}{real vector} with $a=1$. Hence $q_\sigma=-d-\tfrac12\omega(b_\sigma,k)$ is
real and $D_\sigma(\beta)=0$ by~\eqref{eq:volume}, a contradiction.

To \prooflink{algebraic-irrational-values}{exclude algebraic irrational values}, keep $U$ and drop the equation
$d=0$. The space $P_s^{-1}U$ is rational by its description above.
Equation~\eqref{eq:key} exhibits a two-dimensional quotient with maps
and period matrix
\[
  p_{\rm B}(v)=\binom{d+\tfrac12\omega(b_s,k)}a,\qquad
  p_{\rm dR}(v)=\binom da,\qquad
  p_{\rm dR} P_s = S p_{\rm B},\qquad S=\begin{pmatrix}T&Tq\\0&1\end{pmatrix}.
\]
Both projections are rational surjections since $d$ is free and one can
take $k=-ab_s$ on the Betti side and $k=0$ on the de Rham side. The
latter projection preserves degrees $(2,0)$, so $S$ is a
\prooflink{two-dimensional-quotient}{geometric subquotient}. The
\oai{Proofs/GeometricPeriodFields.lean\#L1755}{comparison theorem}~\cite{OAI26}
then implies that every polynomial over $\A$ vanishing at $S$ vanishes
on $SH$, where $H$ is the comparison group defined over $\Q$.

The grading gives $g=S^{-1}\diag(1/4,1)S\in H$. If $q$ were algebraic,
some automorphism $\gamma$ of $\C$ would move $q$, since
$q\in\Q$ is excluded. Rationality of $H$ gives $\gamma(g)\in H$ and
therefore
\[
 u=g\gamma(g)^{-1}
   =\begin{pmatrix}1&3(\gamma(q)-q)/4\\0&1\end{pmatrix}\in H .
\]
But $X_{12}-qX_{11}$ vanishes at $S$ and takes the nonzero value
$3T(\gamma(q)-q)/4$ at $Su$. Thus $q$ is transcendental, as is every
rational translate. This proves~\eqref{eq:goal} and hence injectivity.
\end{proof}

\subsection*{Real periods}
If $0<s(z_i)<1$ for every $i$, the logarithms in
Section~\ref{sec:logs} are real, so $b_s=0$. Thus~\eqref{eq:q} gives
$q=-\sum_i n_i R(s(z_i))/(4\pi^2)$. This real number is rational
when $\beta=0$ and transcendental otherwise.

\subsection*{Formalization}
The \prooflink{definitions}{definitions} and
\prooflink{theorem-statements}{theorem statements}
depend only on \href{https://github.com/leanprover-community/mathlib4/tree/d13f23b723b8a846827a245b89c10fc7d3f11612}{Mathlib}. The
\prooflink{transcendence-criterion}{transcendence criterion}~\eqref{eq:goal},
\prooflink{finite-descent}{finite descent} and
\prooflink{volume-detection-over-number-fields}{volume detection} are combined in
\prooflink{assembly}{\code{ramakrishnan\_degree3\_unconditional}}.
The file \prooflink{main-results}{\code{ShortStatements.lean}}
checks \prooflink{injectivity-and-transcendence}{Theorem~1},
\prooflink{rational-relations}{Corollary~2},
\prooflink{volume-detection}{Lemma~3} and~\eqref{eq:volume} in \href{https://github.com/leanprover/lean4/releases/tag/v4.34.1}{Lean~4.34.1}. All four proofs use
only \href{https://lean-lang.org/doc/reference/latest/Axioms/\#standard-axioms}{\code{propext}, \code{Classical.choice} and \code{Quot.sound}}.
The build \prooflink{openai-patch}{patches} four
OpenAI files to save memory. Lean does not check the
\hyperref[sec:motivation]{Motivation} or the comparison of $\B(K)_\Q$ and $\reg_s$ with $K_3(K)_\Q$ and the Chern class map.

\subsection*{Acknowledgements}
The author thanks Masaki Taniguchi for drawing attention to \href{https://hexagonmath.org/2612.01585v1}{Krisman's preprint}
and Shawn Krisman for corresponding openly about the work behind it. The author directed the research.
Generative AI systems adapted the argument and wrote the Lean
application code and this manuscript.

\end{document}